\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={How many leaves does the hardest halfspace need?},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68Q17, 06E30, 05D05, 60G40, 68T05},
  pdfkeywords={decision trees, halfspaces, majority, vertex isoperimetry, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{fifths_log}{8}{%
  \ifstrequal{#1}{high_a}{96.3}{%
  \ifstrequal{#1}{high_b}{88.4}{%
  \ifstrequal{#1}{high_c}{64.6}{%
  \ifstrequal{#1}{high_d}{33.1}{%
  \ifstrequal{#1}{high_e}{9.9}{%
  \ifstrequal{#1}{high_f}{2.6}{%
  \ifstrequal{#1}{low_a}{89.4}{%
  \ifstrequal{#1}{low_b}{83.4}{%
  \ifstrequal{#1}{low_c}{57.7}{%
  \ifstrequal{#1}{low_d}{28.2}{%
  \ifstrequal{#1}{low_e}{3.3}{%
  \ifstrequal{#1}{low_f}{0.0}{%
  \ifstrequal{#1}{omega_max}{1.059}{%
  \ifstrequal{#1}{omega_min}{0.967}{%
  \ifstrequal{#1}{omega_zero}{0.996}{%
  \ifstrequal{#1}{ratio_a}{1.10}{%
  \ifstrequal{#1}{ratio_b}{1.11}{%
  \ifstrequal{#1}{ratio_c}{1.19}{%
  \ifstrequal{#1}{ratio_d}{1.13}{%
  \ifstrequal{#1}{ratio_e}{1.17}{%
  \ifstrequal{#1}{ratio_f}{1.35}{%
  \ifstrequal{#1}{size_a}{95.3}{%
  \ifstrequal{#1}{size_b}{88.2}{%
  \ifstrequal{#1}{size_c}{63.3}{%
  \ifstrequal{#1}{size_d}{32.5}{%
  \ifstrequal{#1}{size_e}{8.2}{%
  \ifstrequal{#1}{size_f}{2.0}{%
  \ifstrequal{#1}{t_a}{0.976}{%
  \ifstrequal{#1}{t_b}{0.905}{%
  \ifstrequal{#1}{t_c}{0.655}{%
  \ifstrequal{#1}{t_d}{0.345}{%
  \ifstrequal{#1}{t_e}{0.095}{%
  \ifstrequal{#1}{t_f}{0.024}{%
  \ifstrequal{#1}{targets_total}{1337}{%
  \ifstrequal{#1}{tenth_log}{88}{%
  \ifstrequal{#1}{zero_log}{98}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{targets_total}{one thousand three hundred thirty-seven}{%
  \textbf{[MISSING WORD: #1]}}%
}

\title[How many leaves does the hardest halfspace need?]{How many leaves does the hardest halfspace need?}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 31, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/how-many-leaves-does-the-hardest-halfspace-need}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A halfspace labels $d$ fair bits by comparing a weighted sum with a threshold. Let $T_\varepsilon(f)$ be the least number of leaves of a decision tree that asks single bits and differs from $f$ with probability at most $\varepsilon$. For all $d\ge1$ and $0\le\varepsilon<1/2$ we prove that both the largest $T_\varepsilon(f)$ of a halfspace $f$ and the value $T_\varepsilon(V_d)$ of the equal-weight vote lie between absolute positive multiples of $2^{td}/\sqrt{1+td}$, where $t=\cos^2(\pi\varepsilon)$. For odd $d$ the ratio of the two sizes tends to one whenever $T_\varepsilon(V_d)\to\infty$, and every randomized tree for the vote can be matched, in error and in expected number of nodes at each depth, by a randomized tree for any given halfspace. For all $d\ge1$ the maximum over halfspaces at zero error is $\binom{d+1}{\lfloor(d+1)/2\rfloor}$. For errors in a compact subset of $(0,1/2)$ we find the leading factor of $T_\varepsilon(V_d)$, which oscillates. Whether the odd vote is exactly hardest remains open. Companion page and archive: \url{https://mathdiscoveries.org/results/how-many-leaves-does-the-hardest-halfspace-need}.
\end{abstract}

\maketitle

\section{Setting and main results}\label{sec:main}

A linear classifier compares a weighted sum of input bits with a threshold. A decision tree asks for one bit at a time and answers at a leaf. Up to an absolute factor, we determine how many leaves it needs in the worst case to imitate a linear classifier when it may be wrong on a fraction $\varepsilon<1/2$ of the inputs. In the same sense the equal-weight vote is the hardest classifier, at every such error and in every dimension $d\ge1$. Its number of leaves is of order $2^{td}/\sqrt{1+td}$ with $t=\cos^2(\pi\varepsilon)$.

The proof has three parts. First, we show that a tree for a halfspace may ask the bits in order of absolute weight, and we use vertex isoperimetry on the cube to transfer every randomized tree for the odd vote to every other halfspace (Sections~\ref{sec:order}--\ref{sec:prices}). Second, we study the vote. A question helps only if the ones and zeros seen so far are equal in number, for odd $d$, or if the zeros lead by one, for even $d$. Collected level by level, and together with the advantage of the best constant answer, the gains of all such questions form a discrete arcsine law (Sections~\ref{sec:rounding}--\ref{sec:votes}). Third, we combine a law for the best tree of a given depth with these gains, which gives the size law, the additive comparison in odd dimensions and the leading factor (Sections~\ref{sec:depth}--\ref{sec:phase}).

\paragraph{Targets.}
Let $d\ge0$ be an integer and let $X$ be uniform on $\{0,1\}^d$. For $d=0$ there is one input, the empty one. A \emph{target} is a function $f:\{0,1\}^d\to\{0,1\}$. Let $\mathcal H_d$ be the class of \emph{halfspaces} $f(x)=\mathbf 1\{\sum_i w_ix_i\ge\theta\}$ with real $w_i,\theta$, where all weights may vanish. Let $\mathcal R_d$ be the class of targets which, after a permutation of the bits and the complementation of some of them, are nondecreasing in every bit and satisfy
\begin{equation}\label{eq:order}
  f(x_i=1,x_j=0)\ge f(x_i=0,x_j=1)\qquad(i<j)
\end{equation}
for all values of the other bits. Such a choice of transformed coordinates is an \emph{admissible order} for $f$. Throughout, $\mathcal C_d$ denotes either of the two classes. For $1\le m\le d$ and $0\le k\le m+1$ put
\[
  H_{m,k}(x)=\mathbf 1\{x_1+\dots+x_m\ge k\},\qquad V_m=H_{m,\lceil m/2\rceil}.
\]
The \emph{vote} $V_m$ ignores the bits after the first $m$. The cases $k=0$ and $k=m+1$ are the constants.

\begin{lemma}[Halfspaces are ordered]\label{lem:halfspace}
Let $f(x)=\mathbf 1\{\sum_iw_ix_i\ge\theta\}$. Complementing the bits of negative weight and sorting the bits by nonincreasing $|w_i|$, with ties broken arbitrarily, gives an admissible order for $f$. Hence $\mathcal H_d\subseteq\mathcal R_d$.
\end{lemma}

\paragraph{Trees.}
A \emph{tree} is a finite full binary tree whose internal nodes each ask one bit, with no bit repeated on a path, and whose leaves return fixed bits. A single leaf is allowed. The root has depth $0$, and the depth of a tree is its largest leaf depth. Let $a_j(g)$ be the number of internal nodes, or \emph{splits}, of $g$ at depth $j$, and let $L(g)$ be its number of leaves. An \emph{ordered tree} for a given order asks the next bit of that order at every internal node. A \emph{randomized tree} is a probability distribution on trees, drawn independently of $X$. Its \emph{profile} against $f$ is
\[
  P_f(G)=\bigl(\Pr[G(X)\ne f(X)],\ \mathbb Ea_0(G),\dots,\mathbb Ea_{d-1}(G)\bigr),
\]
and profiles are compared coordinate by coordinate.

\begin{lemma}[Node counts]\label{lem:counts}
For every tree $g$ on $d$ bits, $L(g)=1+\sum_{j<d}a_j(g)$, and for every $j\ge0$ the probability that $g$ asks more than $j$ bits of $X$ is $2^{-j}a_j(g)$. The same identities hold for the means of a randomized tree.
\end{lemma}

For $\varepsilon\ge0$ let $T_\varepsilon(f)$ be the least number of leaves of a tree with error at most $\varepsilon$ against $f$, and $R_\varepsilon(f)$ the least expected number of leaves of a randomized tree with this property. Let $D_r(f)$ be the least error of a tree of depth at most $r$. Put
\[
  M_\varepsilon(\mathcal C_d)=\max_{f\in\mathcal C_d}T_\varepsilon(f),\qquad
  W_\varepsilon(\mathcal C_d)=\max_{f\in\mathcal C_d}R_\varepsilon(f).
\]

\begin{lemma}[Attained optima]\label{lem:attained}
Let $d\ge1$ and $\varepsilon\ge0$. The minima $T_\varepsilon(f)$, $R_\varepsilon(f)$ and $D_r(f)$ exist for every target $f$ and every $r\ge0$. The maxima $M_\varepsilon(\mathcal C_d)$, $W_\varepsilon(\mathcal C_d)$ and $\max_{f\in\mathcal C_d}D_r(f)$ exist for both classes. The minimum $Q_K(z)$ defined before Theorem~\ref{thm:leading} is attained whenever it is finite.
\end{lemma}

\begin{lemma}[Repeated questions]\label{lem:repeat}
For every real $\varepsilon$ and every target $f$, the least number of leaves of a tree with error at most $\varepsilon$ against $f$ does not change if trees may ask a bit again on a path. For $\varepsilon\ge0$ this number is $T_\varepsilon(f)$, and for $\varepsilon<0$ no tree of either kind has error at most $\varepsilon$.
\end{lemma}

\paragraph{The size law.}
Throughout, logarithms $\log_2$ have base two, and
\[
\begin{gathered}
  t=\cos^2(\pi\varepsilon),\quad m=\lfloor d/2\rfloor,\quad n=\lfloor mt\rfloor,\\
  c_j=\tbinom{2j}{j},\qquad u_j=4^{-j}c_j,\qquad C_m(i)=\sum_{0\le j<i}u_ju_{m-j}.
\end{gathered}
\]

\begin{theorem}[The hardest halfspace]\label{thm:main}
The following hold.
\begin{enumerate}
  \item There is an absolute constant $K$ with $T_\varepsilon(f)\le K\,T_\varepsilon(V_d)$ for all $d\ge1$, all $0\le\varepsilon<1/2$ and every halfspace $f$ on $d$ bits.
  \item There are absolute constants $0<a\le A$ such that for all $d\ge1$ and $0\le\varepsilon<1/2$ both $T_\varepsilon(V_d)$ and $M_\varepsilon(\mathcal H_d)$ lie between
  \[
    a\,\frac{2^{td}}{\sqrt{1+td}}\qquad\text{and}\qquad A\,\frac{2^{td}}{\sqrt{1+td}} .
  \]
  \item Along every sequence of odd dimensions $d$ and errors $\varepsilon\in[0,1/2)$ with $T_\varepsilon(V_d)\to\infty$, the ratio $M_\varepsilon(\mathcal H_d)/T_\varepsilon(V_d)$ tends to $1$.
\end{enumerate}
\end{theorem}

The exponent has a simple source. A tree that reads a fraction $t$ of the bits in a long vote and then guesses errs with probability close to $\arccos(\sqrt t)/\pi$, by Sheppard's formula for two correlated Gaussian signs \cite{odonnell2021}. Setting this equal to $\varepsilon$ gives $t=\cos^2(\pi\varepsilon)$. Reading $td$ bits in full costs $2^{td}$ leaves, and early stopping on clear majorities saves a factor of order $\sqrt{td}$.

\begin{theorem}[Finite bounds]\label{thm:finite}
Let $d\ge1$ and $0\le\varepsilon<1/2$. Then $C_m(m+1)=1$, and the least integer $p$ with $C_m(p)\ge1-2\varepsilon$ satisfies $n+1\le p\le n+2$. Moreover
\begin{equation}\label{eq:finite}
  \max\Bigl\{1,\frac{c_{n-1}}2\Bigr\}\le R_\varepsilon(V_d)\le T_\varepsilon(V_d)\le M_\varepsilon(\mathcal C_d)\le c_p\le c_{n+2},
\end{equation}
where the left side is $1$ if $n=0$.
\end{theorem}

\begin{theorem}[Uniform size law]\label{thm:uniform}
There are absolute constants $0<a\le A$ such that for all $d\ge1$, all $0\le\varepsilon<1/2$ and both classes $\mathcal C_d$,
\[
  a\,\frac{2^{td}}{\sqrt{1+td}}\le R_\varepsilon(V_d)\le M_\varepsilon(\mathcal C_d)\le A\,\frac{2^{td}}{\sqrt{1+td}} .
\]
\end{theorem}

\begin{corollary}[Logarithm of the size]\label{cor:log}
There is an absolute constant $K$ such that for all $d\ge1$, all $0\le\varepsilon<1/2$ and both classes, each of $\log_2M_\varepsilon(\mathcal C_d)$, $\log_2T_\varepsilon(V_d)$ and $\log_2R_\varepsilon(V_d)$ differs from $td-\frac12\log_2(1+td)$ by at most $K$.
\end{corollary}

\begin{corollary}[Uniform exponent]\label{cor:exponent}
For every $\delta>0$ there is $D$ such that for all $d\ge\max\{D,1\}$, all $0\le\varepsilon<1/2$ and both classes, $|d^{-1}\log_2M_\varepsilon(\mathcal C_d)-t|\le\delta$ and $\log_2T_\varepsilon(f)\le td+\delta d$ for every $f\in\mathcal C_d$.
\end{corollary}

\begin{corollary}[Fixed error]\label{cor:fixed}
For every fixed $0<\varepsilon<1/2$ there are constants $0<a\le A$, depending only on $\varepsilon$, with $a\,2^{td}/\sqrt d\le T_\varepsilon(V_d)\le A\,2^{td}/\sqrt d$ for all $d\ge1$.
\end{corollary}

\begin{table}[t]\papertablefit{1}
\centering
\caption{The vote of $101$ bits. The three columns after $t$ give base-two logarithms of the lower bound in \eqref{eq:finite}, of $R_\varepsilon(V_{101})$ and of the upper bound $c_p$, rounded to one decimal place. The last column divides $R_\varepsilon(V_{101})$ by $2^{td}/\sqrt{1+td}$. Values are floating-point results of \texttt{compute.py}.}
\label{tab:vote}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rccccc@{}}
\toprule
$\varepsilon$ & $t$ & lower & $\log_2R_\varepsilon$ & $\log_2c_p$ & ratio\\
\midrule
$1/20$ & \val{t_a} & \val{low_a} & \val{size_a} & \val{high_a} & \val{ratio_a}\\
$1/10$ & \val{t_b} & \val{low_b} & \val{size_b} & \val{high_b} & \val{ratio_b}\\
$1/5$ & \val{t_c} & \val{low_c} & \val{size_c} & \val{high_c} & \val{ratio_c}\\
$3/10$ & \val{t_d} & \val{low_d} & \val{size_d} & \val{high_d} & \val{ratio_d}\\
$2/5$ & \val{t_e} & \val{low_e} & \val{size_e} & \val{high_e} & \val{ratio_e}\\
$9/20$ & \val{t_f} & \val{low_f} & \val{size_f} & \val{high_f} & \val{ratio_f}\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:vote} shows the scale of these numbers. A vote of $101$ bits needs about $2^{\val{zero_log}}$ leaves without error, by Theorem~\ref{thm:zeromax} below. For randomized trees with error $1/10$ the least expected number $R_\varepsilon(V_{101})$ is about $2^{\val{tenth_log}}$, and with error $2/5$ it is about $2^{\val{fifths_log}}$. The bounds in \eqref{eq:finite} differ by at most the factor $2c_{n+2}/c_{n-1}<128$ for $n\ge1$.

The vote is also an optimal stopping problem. Let $S_j=X_1+\dots+X_j$. A \emph{stopping rule} is a map $\tau$ from inputs to $\{0,\dots,d\}$ for which the event $\{\tau=j\}$ depends only on the first $j$ bits.

\begin{proposition}[Stopping formula]\label{prop:stopping}
For $d\ge1$ and $0\le\varepsilon<1/2$, $T_\varepsilon(V_d)$ is the minimum of $\mathbb E\,2^\tau$ over the stopping rules $\tau$ with $\mathbb E\min(q,1-q)\le\varepsilon$, where $q=\Pr[V_d(X)=1\mid\tau,S_\tau]$.
\end{proposition}

\paragraph{Zero error.}
For a target $f$ let $\mu_j$ be the fraction of the inputs with exactly $j$ ones that $f$ labels $1$, for $0\le j\le d$, and put $\mu_{-1}=0$ and $\mu_{d+1}=1$. Define $B(f)=\sum_{j=0}^{d+1}(\mu_j-\mu_{j-1})\binom{d+1}j$. For $d\ge1$ the \emph{central thresholds} are $H_{d,k}$ with $k=\lceil d/2\rceil$ or $k=\lfloor d/2\rfloor+1$. There is one for odd $d$ and there are two for even $d$.

\begin{theorem}[Exact trees]\label{thm:zero}
Let $d\ge1$ and let $f$ be nondecreasing in every bit. Then $T_0(f)\le B(f)$, with equality exactly when $f=H_{d,k}$ for some $0\le k\le d+1$.
\end{theorem}

\begin{theorem}[Largest exact trees]\label{thm:zeromax}
Let $d\ge1$. The largest $T_0(f)$ over all targets that are nondecreasing in every bit, and also $M_0(\mathcal C_d)$, equals $\binom{d+1}{\lfloor(d+1)/2\rfloor}$. Among the nondecreasing targets the maximizers are exactly the central thresholds. In $\mathcal C_d$ they are exactly the targets obtained from a central threshold by complementing any set of input bits, which may be empty.
\end{theorem}

\paragraph{Transfer from thresholds.}
The upper bound for a halfspace $f$ compares it with a threshold $h$. The two targets need not agree on any input, so a tree for $h$ cannot simply be reused for $f$. The next theorem says exactly when every randomized tree for $h$ still has a counterpart for $f$ with no larger error and no more splits at any depth. Only the balance of the two targets matters.

\begin{theorem}[Profile criterion]\label{thm:profile}
Let $d\ge1$, let $f\in\mathcal R_d$ with a fixed admissible order, and let $h=H_{d,k}$ with $0\le k\le d+1$. The following are equivalent.
\begin{enumerate}
  \item For every randomized tree $G$ there is a randomized ordered tree $F$ for this order with $P_f(F)\le P_h(G)$.
  \item $\bigl|\Pr[h(X)=1]-\tfrac12\bigr|\le\bigl|\Pr[f(X)=1]-\tfrac12\bigr|$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Transfer from the odd vote]\label{cor:oddtransfer}
Let $d$ be odd and let $f\in\mathcal R_d$ with a fixed admissible order. For every randomized tree $G$ there is a randomized ordered tree $F$ for this order with $P_f(F)\le P_{V_d}(G)$.
\end{corollary}

\begin{proposition}[Order costs nothing]\label{prop:order}
Let $d\ge1$ and let $f\in\mathcal R_d$ with a fixed admissible order. Every tree $g$ can be replaced by an ordered tree for this order with the same number of splits at every depth and no larger error against $f$.
\end{proposition}

\paragraph{Comparison with the vote at each error.}
For $d\ge1$ let $b_d=1$ if $d$ is odd and $b_d=2$ if $d$ is even, and put $B_*=b_dR_\varepsilon(V_d)$. Let $j_*\ge0$ be the least integer with $c_{j_*}\ge2B_*$.

\begin{theorem}[Comparison with the vote]\label{thm:compare}
For $d\ge1$, $0\le\varepsilon<1/2$ and both classes, $R_\varepsilon(V_d)\le W_\varepsilon(\mathcal C_d)\le B_*$ and
\[
  M_\varepsilon(\mathcal C_d)\le\lceil B_*\rceil+\min(d-1,\,2j_*+6).
\]
If $d$ is odd, then also $0\le M_\varepsilon(\mathcal C_d)-T_\varepsilon(V_d)\le\min(d-1,2j_*+6)$.
\end{theorem}

So in odd dimensions the vote is hardest up to an additive term. By the next lemma this term is at most logarithmic in the size of the vote.

\begin{lemma}[Size of the additive term]\label{lem:additive}
There is an absolute constant $K$ such that for all $d\ge1$ and $0\le\varepsilon<1/2$ the number $2j_*$ differs from $\log_2B_*+\frac12\log_2(1+\log_2B_*)$ by at most $K$.
\end{lemma}

\begin{corollary}[Ratio in odd dimensions]\label{cor:ratio}
The following hold.
\begin{enumerate}
  \item Consider a sequence of odd $d$, errors $\varepsilon\in[0,1/2)$ and choices of the class $\mathcal C_d$. Then $T_\varepsilon(V_d)\to\infty$ if and only if $td\to\infty$, and in this case $M_\varepsilon(\mathcal C_d)/T_\varepsilon(V_d)\to1$.
  \item For every fixed $0\le e<1/2$ this ratio tends to $1$ uniformly over $0\le\varepsilon\le e$ and both classes as the odd dimension grows.
\end{enumerate}
\end{corollary}

\begin{proposition}[Depth of an optimal vote tree]\label{prop:votedepth}
Let $d$ be odd, let $0\le\varepsilon<1/2$, and let $i\ge0$ be the least integer with $c_i\ge T_\varepsilon(V_d)$. Some tree with error at most $\varepsilon$ against $V_d$ and exactly $T_\varepsilon(V_d)$ leaves has depth at most $4i+2\lceil\log_2(2i+1)\rceil+2$.
\end{proposition}

\begin{proposition}[Rounding]\label{prop:rounding}
Let $d\ge1$, $f\in\mathcal R_d$ and $0\le\varepsilon<1/2$. Then $T_\varepsilon(f)\le\lceil R_\varepsilon(f)\rceil+d-1$.
\end{proposition}

\begin{proposition}[Rounding is sharp]\label{prop:roundsharp}
For every $d\ge1$ the target $H_{d,d}$ belongs to $\mathcal R_d$ and attains equality in Proposition~\ref{prop:rounding} at $\varepsilon=2^{-d}(1-1/d)\in[0,1/2)$.
\end{proposition}

\begin{proposition}[The even factor two is optimal]\label{prop:evensharp}
Let $d=2m$ with $m\ge1$ and $\varepsilon=(1-u_m)/2\in[0,1/2)$. Then $R_\varepsilon(V_d)=1$ and $R_\varepsilon(V_{d-1})=2-1/d$. Hence $W_\varepsilon(\mathcal C_d)\ge(2-1/d)R_\varepsilon(V_d)$ for both classes.
\end{proposition}

\paragraph{The leading factor.}
Fix an integer $K\ge0$. For each integer $-2K\le i\le2K$ choose a distribution on ordered trees on $4K+1$ bits. Give the root of the $i$th tree the \emph{margin} $2i$, and let each answer $1$ raise the margin by one and each answer $0$ lower it by one. Every split costs one unit. A split at depth $2(K+l)$ with margin zero earns the reward $4^{-l}$, for $-K\le l\le K$, and no other split earns anything. Add the expected costs over all $i$ and multiply by $4^{-K}$, and do the same with the rewards. For real $z$ let $Q_K(z)$ be the least resulting cost when the resulting reward is at least $K+z$, with value $+\infty$ if this is impossible. Write $\{y\}=y-\lfloor y\rfloor$.

\begin{theorem}[Leading factor]\label{thm:leading}
There is a function $F:\mathbb R\to(0,\infty)$ with the following properties.
\begin{enumerate}
  \item $F$ is continuous and convex, and $F(z+1)=4F(z)$ for all real $z$.
  \item $F$ is affine with slope $2$ on some interval of length $1/4$.
  \item The continuous function $4^{-z}F(z)$, which has period $1$, is not constant.
  \item Let $0<\varepsilon_0\le\varepsilon_1<1/2$. Uniformly over $\varepsilon_0\le\varepsilon\le\varepsilon_1$, as $d\to\infty$,
  \begin{equation}\label{eq:leading}
    T_\varepsilon(V_d)=\frac{c_n}{b_d}\Bigl[F\bigl(\{mt\}+\tfrac14+\tfrac t2\bigr)+o(1)\Bigr].
  \end{equation}
  The same holds for $R_\varepsilon(V_d)$ and, along odd $d$, for $M_\varepsilon(\mathcal C_d)$ and $W_\varepsilon(\mathcal C_d)$ for both classes.
  \item For every integer $H\ge1$ there is a constant $A_H>0$ such that for all sufficiently large $K$ and all $|z|\le H$ the value $Q_K(z)$ is finite and $|Q_K(z)-F(z)|\le A_H2^{-K}$.
\end{enumerate}
\end{theorem}

Write $\omega(z)=4^{-z}F(z)$ and $z=mt-n+\frac14+\frac t2$. Since $c_n\sim4^n/\sqrt{\pi n}$ and $n\sim mt$, \eqref{eq:leading} reads, with the same uniformity,
\begin{equation}\label{eq:wave}
  T_\varepsilon(V_d)=\frac{\beta_d\,2^{td}}{\sqrt{\pi td}}\bigl(\omega(z)+o(1)\bigr),\quad
  \beta_d=\begin{cases}2,&d\text{ odd},\\2^t,&d\text{ even}.\end{cases}
\end{equation}
As an estimate of $\omega$ we computed $4^{-z}Q_{12}(z)$ at the $60$ points $z=i/60$ with $0\le i<60$. These values lie between about \val{omega_min} and \val{omega_max}. So the computation suggests that the factor $\omega(z)$ varies by several percent. The oscillation comes from the position of $mt$ between two integers, that is, from how much of the last useful level has to be filled.

Our last comparison concerns even dimensions, where a vote that ignores one bit can be harder than the full vote.

\begin{theorem}[Two votes on $2m$ bits]\label{thm:pair}
Fix $0<\varepsilon<1/2$. Let $\Lambda(V_a)$ denote $T_\varepsilon(V_a)$ throughout, or $R_\varepsilon(V_a)$ throughout, and put $\rho_m=\Lambda(V_{2m-1})/\Lambda(V_{2m})$, both votes being on $2m$ bits.
\begin{enumerate}
  \item $\liminf_{m\to\infty}\rho_m\ge2/(1+3t)$.
  \item $(\rho_1\rho_2\cdots\rho_h)^{1/h}\to2^{1-2t}$ as $h\to\infty$.
  \item If $t<1/3$, then $\rho_m>1$ for all sufficiently large $m$.
  \item If $\varepsilon>1/4$, then $\rho_m>1$ for infinitely many $m$.
\end{enumerate}
\end{theorem}

\paragraph{Trees of a given depth.}
The upper bound in \eqref{eq:finite} rests on an exact law for depth.

\begin{proposition}[Best tree of a given depth]\label{prop:depth}
Let $d\ge1$, let $f\in\mathcal R_d$ with a fixed admissible order, and let $0\le r\le d$. Then $D_r(f)$ is the error of reading the first $r$ bits in this order and returning the more likely value of $f$ given these bits, with ties returned as $1$.
\end{proposition}

\begin{theorem}[Worst error at a given depth]\label{thm:depth}
Let $d\ge1$. For both classes $\max_{f\in\mathcal C_d}D_d(f)=0$. For $0\le r<d$ let $s$ be the largest odd integer at most $d-r$, put $a=r+s$, and let $Z$ be binomial with $s$ trials of success probability $1/2$. With $p_j=\Pr[Z\ge\lceil a/2\rceil-j]$,
\[
  \max_{f\in\mathcal C_d}D_r(f)=D_r(V_a)=2^{-r}\sum_{j=0}^r\binom rj\min(p_j,1-p_j).
\]
\end{theorem}

\paragraph{Open questions.}
We do not know whether $M_\varepsilon(\mathcal C_d)=T_\varepsilon(V_d)$ for all odd $d$. For even $d\ge2$ it is open whether $W_\varepsilon(\mathcal C_d)$ is always the larger of $R_\varepsilon(V_d)$ and $R_\varepsilon(V_{d-1})$, and whether the same holds for $M_\varepsilon$ and $T_\varepsilon$. Exact enumeration confirms the two statements about $M_\varepsilon$ for $1\le d\le6$, but we prove none of the three. The constants $a$, $A$ and $K$ above are not optimized. We treat only uniform independent bits.

\paragraph{Prior work.}
At zero error the order of the questions was understood before. Fiat and Pechyony \cite{fiat2004} study top-down trees for linear threshold functions and read-once formulas in disjunctive normal form. Blanc, Lange and Tan \cite{blanc2020} describe their result as follows: for these targets the heuristic that asks the most influential bit builds an exact tree of optimal size. Wegener \cite{wegener1984} gives efficient constructions of optimal trees for symmetric functions. We could open neither \cite{fiat2004} nor \cite{wegener1984}, so our comparison uses that description of the first and an indexed summary of the second. We claim no novelty for the optimality of the natural order at zero error or for the exact size of a threshold.

For approximation of the majority function by formulas in disjunctive normal form, O'Donnell and Wimmer \cite{odonnell2007} prove that size $\exp(O(\sqrt n))$ suffices on $n$ bits at every constant error strictly between $0$ and $1/2$, and that this is best possible up to the constant in the exponent (Theorem~1.6). At such an error decision trees need a number of leaves that is exponential in the number of bits, so the two models differ sharply. Kalman and Moscovich \cite{kalman2026} minimize the expected number of evaluated voters in an ensemble by linear programming. Their cost is the mean depth rather than the number of leaves. We know four further works only from their abstracts. Chistopolskaya and Podolskii \cite{chistopolskaya2022} bound the depth of exact trees with stronger questions for the majority function. Chattopadhyay et al.\ \cite{chattopadhyay2023} bound the deterministic size of a total function in terms of its randomized size. Akutsu, Melkman and Takasu \cite{akutsu2023} represent the majority function by a bag of small trees. Gross \cite{gross2022} studies the running time of fractional query algorithms. In the material we examined we found no size law for halfspaces that holds at every error, no comparison of all halfspaces with the vote at positive error, and no leading factor. The isoperimetric input is Harper's theorem \cite{harper1966}, which we use as stated by R\"aty \cite{raty2019}.

\section{Exact trees and the order of the questions}\label{sec:order}

\begin{proof}[Proof of Lemmas~\ref{lem:halfspace}--\ref{lem:repeat}]
Replacing $x_i$ by $1-x_i$ for the negative weights adds a constant to the linear form and makes every weight $|w_i|$. The target is then nondecreasing, and moving a $1$ to a bit of at least equal weight does not lower the form. This is Lemma~\ref{lem:halfspace}. A full binary tree has one more leaf than internal nodes, and a fixed node at depth $j$ is reached with probability $2^{-j}$, since its path prescribes $j$ distinct bits. Summation and averaging give Lemma~\ref{lem:counts}. There are finitely many trees without repeated questions on $d$ bits, and finitely many targets. Distributions on a finite set form a compact simplex on which errors, costs and rewards are linear, so all optima in Lemma~\ref{lem:attained} exist. If a node asks a bit already asked above it, one of its subtrees is never reached. Replacing the node by its other subtree removes at least one leaf and does not change the output. Errors are never negative, and Lemma~\ref{lem:repeat} follows.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:zero} and~\ref{thm:zeromax}]
Let $f$ be nondecreasing. Read the bits in a uniformly random order until the restriction of $f$ is constant. A prefix is internal exactly when its restriction takes different values at the top and the bottom of the corresponding face. So the expected number of leaves is one plus a linear functional of $f$, and this functional is invariant under permutations of the bits. It has the same value at the average of $f$ over all permutations, which equals $\mu_j$ on the inputs with $j$ ones. By turning on bits in random order one sees that $\mu_j$ is nondecreasing in $j$. The average is therefore the convex combination of the $H_{d,k}$ with weights $\mu_k-\mu_{k-1}$.

Every first question on a nonconstant threshold $H_{d,k}$ leaves the thresholds with parameters $k$ and $k-1$ on $d-1$ bits. By induction and Pascal's identity, every order, and also an optimal exact tree, uses exactly $\binom{d+1}k$ leaves. Hence the expected size is $B(f)$, so $T_0(f)\le B(f)$, with equality for thresholds.

If $f$ is not a threshold, it varies on the inputs with some fixed number of ones. Any two such inputs are connected by exchanges of a one with a zero, so $f$ changes along one exchange of bits $i$ and $j$. With the other bits fixed, monotonicity forces the remaining function of two bits to depend on exactly one of them. An order that reads the fixed bits first and the irrelevant bit next uses four leaves on this face, where two suffice. So some order is not optimal, and $T_0(f)<B(f)$. Finally $B(f)$ is an average of the numbers $\binom{d+1}k$, which gives the maximum and the maximizers. Every target in $\mathcal C_d$ becomes nondecreasing after a permutation and complementations, which preserve sizes. Central thresholds are invariant under permutations and stay halfspaces under complementation. This gives the claim for both classes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:order}]
We may assume that $f$ is nondecreasing and satisfies \eqref{eq:order}. Both properties pass to restrictions. We use induction on the number of free bits. Let $i$ be the first free bit. If the root asks $i$, apply induction to both children. Otherwise the root asks some $j$, and by induction each child that splits asks $i$ first. It suffices to bring $i$ to the root without changing the counts, since then induction applies to the children.

If both children split, exchange the two questions and route to the same four subtrees. If neither splits, choose optimal labels, which may be taken nondecreasing in $x_j$. A constant prediction needs no change, and the prediction $x_j$ may be replaced by $x_i$, which does at least as well by \eqref{eq:order}.

Suppose exactly one child splits. Complementing all inputs and the output preserves the assumptions, so we may assume that the leaf returns $1$. We may also assume that the leaf is at $x_j=1$. Indeed, let the splitting child $g$ be at $x_j=1$. Its improvement over the constant $1$ is the mean of $\mathbf 1\{g=0\}(1-2f)$, which does not decrease when $g$ is moved to $x_j=0$, because $f$ is nondecreasing in $x_j$. Now exchange $i$ and $j$ in the two questions. The predictions at $x_i=x_j$ stay the same. At $(x_i,x_j)=(1,0),(0,1)$ they were $b,1$, where $b$ depends on the remaining bits, and they become $1,b$. By \eqref{eq:order} the error does not increase.
\end{proof}

\section{Two restrictions and two shadows}\label{sec:shadows}

When the first bit of an ordered target is asked, the target splits into two restrictions with $x$ and $y$ positive inputs. The order forces $x$ and $y$ apart, and the thresholds are the targets where they are closest. This section makes that precise and derives an inequality for concave functions of $x$ and $y$. In Section~\ref{sec:prices} the concave function is a bound for the cost of the restrictions.

\paragraph{Neighborhoods.}
Identify $\{0,1\}^N$ with the subsets of $\{1,\dots,N\}$. For a family $\mathcal A$ let $N[\mathcal A]$ be the family of sets at distance at most one from $\mathcal A$. Order the sets by size, and within a size put $S$ before $S'$ if the least element of their symmetric difference lies in $S$. Harper's theorem \cite{harper1966}, in the form of \cite[Theorem~1]{raty2019}, says that the initial segment of a given size minimizes $|N[\mathcal A]|$. Let $\nu(x)$ be the minimum for size $x$. The neighborhood of an initial segment is again an initial segment.

For $N\ge0$ and $0\le i\le N+1$ let $P_i^N=\sum_{j<i}\binom Nj$, the size of the threshold whose positive inputs have fewer than $i$ zeros. For $N\ge1$ and $0\le i\le N$ let $Q_i^N=2P_i^{N-1}$, the size of the same threshold on $N-1$ bits with one ignored bit. By Pascal's identity $P_i^N$ is the midpoint of $Q_{i-1}^N$ and $Q_i^N$ for $1\le i\le N$. Indices below the range mean $0$ and indices above it mean $2^N$.

Let $f$ be ordered and nondecreasing on $N+1$ bits, and let $x$ and $y$ be the numbers of positive inputs with first bit $0$ and $1$. We call $(x,y)$ a \emph{feasible pair}. The positive family for first bit $1$ contains the neighborhood of the family for first bit $0$: raising a bit uses monotonicity, and lowering a bit from $1$ to $0$ while raising the first bit uses \eqref{eq:order}. Hence $y\ge\nu(x)$.

\begin{lemma}\label{lem:path}
Let $N\ge1$. Let $\Gamma$ be the polygonal path through the points $(P^N_{i-1},P^N_i)$ for $0\le i\le N+2$, and $\Gamma'$ the path through $(Q^N_{i-1},Q^N_i)$ for $0\le i\le N+1$. For every feasible pair $(x,y)$, the point $(a,b)$ of either path with $a+b=x+y$ satisfies $x\le a\le b\le y$.
\end{lemma}

\begin{proof}
Both coordinates are nondecreasing along each path, and $a\le b$ on it. It suffices to show that some point of the path has first coordinate $x$ and second coordinate at most $\nu(x)$, since moving along the path to the sum $x+y$ then raises the first coordinate. The case $x=0$ is clear. At $x=P_k^N$ the initial segment consists of the sets with fewer than $k$ elements, and $\nu(x)=P^N_{k+1}$. Between $P^N_k$ and $P^N_{k+1}$ it adds $k$-sets. If a fraction $\varphi$ of the $k$-sets is present, then at least a fraction $\varphi$ of the $(k+1)$-sets is covered, since a uniform $(k+1)$-set with a uniform element deleted is a uniform $k$-set. This proves the claim for $\Gamma$.

The $k$-sets containing the element $1$ come first. When they are all present, the segment has size $Q^N_k$ and its neighborhood has size $Q^N_{k+1}$. The deletion argument applies separately to the sets containing $1$, where the deleted element differs from $1$, and to the sets avoiding $1$. So $\nu$ lies above the path through $(P_k,P_{k+1})$, $(Q_k,Q_{k+1})$, $(P_{k+1},P_{k+2})$. By the midpoint property this is part of $\Gamma'$.
\end{proof}

\paragraph{A product inequality.}
For a family $\mathcal A$ of $k$-sets let $\partial^+\mathcal A$ be the family of $(k+1)$-sets that contain a member of $\mathcal A$, and $\partial^-\mathcal A$ the family of $(k-1)$-sets contained in a member.

\begin{lemma}\label{lem:product}
Let $1\le k<N$ and let $\mathcal A,\mathcal B$ be families of $k$-subsets of $\{1,\dots,N\}$ with $|\mathcal A|+|\mathcal B|\le\binom Nk$. Then $|\partial^+\mathcal A|\,|\partial^-\mathcal B|\ge|\mathcal A|\,|\mathcal B|$.
\end{lemma}

\begin{proof}
Harper's theorem, applied after adding all sets with fewer than $k$ elements, shows that an initial segment of the $k$-sets minimizes $|\partial^+\mathcal A|$. By complementation a final segment minimizes $|\partial^-\mathcal B|$. We may therefore assume that $\mathcal A$ and $\mathcal B$ are an initial and a final segment. They are disjoint.

Group the pairs $(S,S')\in\mathcal A\times\mathcal B$ by $I=S\cap S'$ and $J=S\cup S'$, and let $|J\setminus I|=2h$ with $h\ge1$. In one group the sets $S\setminus I$ form a family $\mathcal U$ of $h$-subsets of the $2h$-set $J\setminus I$. It contains no two complementary sets, since $\mathcal A$ and $\mathcal B$ are disjoint. So $|\mathcal U|\le\binom{2h-1}{h-1}$, which is the number of $h$-sets containing a given element. An initial segment of size $|\mathcal U|$ thus consists of sets containing the first element. After its removal they are $(h-1)$-subsets of a set with $2h-1$ elements, where the layers $h-1$ and $h$ have equal size. By the deletion argument their upper shadow is at least as large as the segment, so $|\partial^+\mathcal U|\ge|\mathcal U|$. Each $U\in\partial^+\mathcal U$ gives the pair $(I\cup U,\,J\setminus U)\in\partial^+\mathcal A\times\partial^-\mathcal B$, whose intersection is $I$ and whose union is $J$. Distinct $U$ and distinct groups give distinct pairs, and summation proves the claim.
\end{proof}

\begin{lemma}[Supporting lines]\label{lem:lines}
Let $N\ge1$, let $G$ be concave on $[0,2^N]$, and let $(a,b)=(P^N_{i-1},P^N_i)$ with $0\le i\le N+2$. There is a real $\lambda$ such that every feasible pair satisfies
\begin{equation}\label{eq:line}
  G(x)+G(y)\le G(a)+G(b)+\lambda(x+y-a-b).
\end{equation}
\end{lemma}

\begin{proof}
On integers $G$ is an affine function plus a combination, with nonnegative coefficients, of the functions $\min(\cdot,s)$ with integers $0<s<2^N$. Affine functions satisfy \eqref{eq:line} with equality, and the inequalities may be added. So let $G=\min(\cdot,s)$. For $s\le a$ take $\lambda=0$, and for $s\ge b$ take $\lambda=1$. Let $a<s<b$. Then $k=i-1$ satisfies $1\le k<N$, because the first and last layers have one element. Put $\Delta=b-a=\binom Nk$ and $\ell=s-a$, and let $\delta>0$ be the least value of $|\partial^+\mathcal A|/|\mathcal A|$ over families $\mathcal A$ of between $1$ and $\ell$ sets of size $k$. By Lemma~\ref{lem:product}, $|\partial^-\mathcal B|\ge|\mathcal B|/\delta$ whenever $|\mathcal B|\le\Delta-\ell$. We verify \eqref{eq:line} with $\lambda=1/(1+\delta)$, using $y\ge\nu(x)$.

If $x>a$, the initial segment of size $x$ contains all layers below $k$ and at least $v=\min(x-a,\ell)$ sets of size $k$, so $y\ge b+\delta v$. The left side of \eqref{eq:line} exceeds $G(a)+G(b)$ by $v\le\lambda(x+y-a-b)$. If $x\le a$ and $y\ge b$, the difference is $x-a\le\lambda(x+y-a-b)$, since $0\le\lambda\le1$.

Let $x\le a$ and $y<b$, and put $w=a-x$, $v=b-y$ and $v'=\min(v,\Delta-\ell)$. We claim $\delta w\ge v'$. If $w\ge\binom N{k-1}$, this follows from Lemma~\ref{lem:product} applied to any $v'$ sets of size $k$. Otherwise the initial segment of size $x$ contains all layers below $k-1$ and some $(k-1)$-sets, so its neighborhood contains all layers below $k$ and misses at least $v$ sets of size $k$. The lower shadow of these missing sets consists of missing $(k-1)$-sets, of which there are $w$, and the claim follows again. The loss on the left side of \eqref{eq:line} is $w+v-v'$, and $w+v-v'\ge(w+v)/(1+\delta)$ because $\delta w\ge v'$ and $v\ge v'$.
\end{proof}

\section{Prices and the transfer}\label{sec:prices}

\begin{proof}[Proof of Theorem~\ref{thm:profile} and Corollary~\ref{cor:oddtransfer}]
For necessity let $G$ be a single leaf with the better label for $h$. A matching $F$ has no splits, so the best constant error for $f$ is at most that for $h$. For a target with positive fraction $q$ this error is $\frac12-|q-\frac12|$, which gives (2).

For sufficiency fix prices $\kappa_0,\dots,\kappa_{d-1}\ge0$. For a target on $k$ free bits, consider the least value over ordered trees of the \emph{number} of wrong inputs plus the sum of the prices of the splits, where a split at local depth $j$ costs $\kappa_{d-k+j}$. We construct concave functions $G_k$ on $[0,2^k]$ with $G_k(v)=G_k(2^k-v)$ that bound this value for every ordered nondecreasing target with $v$ positive inputs, with equality for the thresholds, whose sizes are the numbers $P^k_i$. Take $G_0=0$, and let $G_1$ interpolate linearly between the values $0,\min(1,\kappa_{d-1}),0$ at $0,1,2$.

Let $k\ge2$ and $N=k-1$. Apply Lemma~\ref{lem:lines} to $G_N$. For each $i$ the right side of \eqref{eq:line} is an affine function of $v=x+y$. Let $U(v)$ be the minimum of all these functions and of their reflections $v\mapsto2^k-v$. The reflections are valid as well, since $(2^N-y,2^N-x)$ is feasible whenever $(x,y)$ is, by complementing inputs and output. So $U$ is concave and symmetric, and $G_N(x)+G_N(y)\le U(x+y)$ for every feasible pair. The threshold of size $P_i^k$ has the restriction sizes $(P^N_{i-1},P^N_i)$, so $U(P^k_i)=G_N(P^N_{i-1})+G_N(P^N_i)$. Put
\[
  G_k(v)=\min\{v,\ 2^k-v,\ \kappa_{d-k}+U(v)\}.
\]
Stopping costs $\min(v,2^k-v)$, and splitting costs $\kappa_{d-k}$ plus the two child values, so induction proves the bound and the equality for thresholds.

If (2) holds, the size of $h$ is a convex combination of the size of $f$ and its reflection. By concavity and symmetry the least priced value for $f$ is at most $G_d$ at the size of $h$, which is the least priced value for $h$. By Proposition~\ref{prop:order} this last value is a minimum over all trees, since every permutation of the bits, without complementations, is an admissible order for $h$.

So far the tree for $f$ may depend on the prices. It remains to serve all prices with one randomized tree. Let $\mathcal K$ be the convex hull of the profiles $P_f(g)$ of ordered trees $g$, plus the nonnegative orthant. It is closed and convex. Let $\pi=P_h(G)$. Every nonnegative linear functional has a value on $\mathcal K$ that is at most its value at $\pi$. If the coefficient of the error is positive, scale it to $2^d$ and average the comparison above over $G$. If it is zero, use a single leaf. Suppose $\pi\notin\mathcal K$, and let $\pi'$ be the point of $\mathcal K$ nearest to $\pi$. Then $(\pi'-\pi)\cdot(\eta-\pi')\ge0$ for all $\eta\in\mathcal K$. Since $\mathcal K$ contains $\pi'$ plus the orthant, $\pi'-\pi$ has nonnegative coordinates, and this functional is strictly larger on $\mathcal K$ than at $\pi$. This is a contradiction. So $\pi\in\mathcal K$, which is (1).

If $d$ is odd, then $\Pr[V_d(X)=1]=1/2$ and (2) holds for $h=V_d$.
\end{proof}

\section{Rounding a randomized tree}\label{sec:rounding}

Fix $f\in\mathcal R_d$ with an admissible order, and an integer $1\le h\le d$. Let $R^{(h)}$ be the least expected number of leaves of a randomized tree with error at most $\varepsilon$ and depth at most $h$, if one exists. We prove
\begin{equation}\label{eq:round}
  T_\varepsilon(f)\le\lceil R^{(h)}\rceil+h-1 .
\end{equation}

By Proposition~\ref{prop:order} an optimal mixture may use ordered trees, and we label all leaves optimally. An ordered tree of depth at most $h$ is then a set of nodes of the full tree of depth $h$ that is closed under ancestors, namely the set of its splits. For a node $v$ let $e(v)$ be the least probability of reaching $v$ and erring there with a constant answer. The \emph{gain} $g(v)=e(v)-e(v0)-e(v1)$ of a split is nonnegative, and by telescoping the tree with splits $\mathcal S$ has error $e(\mathrm{root})-\sum_{v\in\mathcal S}g(v)$ and $1+|\mathcal S|$ leaves.

Let $\pi_v$ be the probability that $v$ is a split of the random tree. It does not increase along paths. For uniform $\theta\in(0,1)$ the sets $\{v:\pi_v\ge\theta\}$ form a mixture on a chain of closed sets with the same expected size and error. At most two sets of the chain are needed: with three or more, move their probabilities along a line that keeps the total and the expected error. By optimality the expected size is constant on this line, so we may move until one probability vanishes. If one set remains, we are done.

Otherwise let the sets be $\mathcal S\subsetneq\mathcal S'$, with probability $\beta\in(0,1)$ on $\mathcal S'$. List the $l=|\mathcal S'\setminus\mathcal S|$ extra nodes in preorder, so that each node comes before its descendants and the subtree of the answer $0$ before that of the answer $1$. Put $k=\lceil\beta l\rceil$. By averaging, some cyclic block of $k$ consecutive entries has total gain at least $\beta\sum_{v\in\mathcal S'\setminus\mathcal S}g(v)$. Add this block to $\mathcal S$ together with the missing ancestors of its first entry. The result is closed under ancestors. Indeed, every ancestor of an entry lies in $\mathcal S$ or in the list, and only the latter can be missing. A subtree is contiguous in preorder. So an ancestor in the list of a later entry of the block either lies in the block or is an ancestor of its first entry. A part of the block that wraps around starts at the beginning of the list, so it contains all ancestors in the list of its entries. The first entry has at most $h-1$ ancestors. So the new tree has error at most $\varepsilon$ and at most $1+|\mathcal S|+k+h-1=\lceil R^{(h)}\rceil+h-1$ leaves. This proves \eqref{eq:round}.

\begin{proof}[Proof of Proposition~\ref{prop:rounding}]
Every tree without repeated questions has depth at most $d$, so $R^{(d)}=R_\varepsilon(f)$, and \eqref{eq:round} with $h=d$ is the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:roundsharp}]
The natural order is admissible for $H_{d,d}$. A tree with error below $2^{-d}$ is exact, and its path for the input $(1,\dots,1)$ reads all $d$ bits. So it has at least $d+1$ leaves, and stopping at the first $0$ attains this. Using this tree with probability $1/d$ and the constant $0$ otherwise gives error $2^{-d}(1-1/d)$ and two expected leaves. One expected leaf is not enough, because a constant errs with probability at least $2^{-d}$. Hence $\lceil R_\varepsilon(H_{d,d})\rceil=2$ and $T_\varepsilon(H_{d,d})=d+1$.
\end{proof}

\section{The vote}\label{sec:votes}

\begin{proof}[Proof of Proposition~\ref{prop:stopping}]
By Proposition~\ref{prop:order} we may use ordered trees for a vote. These correspond to stopping rules, since the decision to stop at depth $j$ depends only on the first $j$ bits. Given a prefix, the conditional probability of a positive vote depends only on its length and its number of ones. So the optimal labels give the error $\mathbb E\min(q,1-q)$, and each leaf at depth $j$ contributes $2^{-j}2^j=1$ to $\mathbb E\,2^\tau$.
\end{proof}

\paragraph{Gains.}
Call $1-2\,\mathrm{error}$ the \emph{advantage}, so that a split adds twice its gain. After $l$ bits with $s$ ones, let the \emph{margin} be $2s-l$ for odd $d$ and $2s-l+1$ for even $d$. The vote is positive exactly when the margin plus the signed sum of the unread bits is positive, and this total is never zero. By symmetry the sign of a nonzero margin is an optimal label. A split at nonzero margin gains nothing, since its children have margins of the same weak sign. At margin zero the number of unread bits is odd, say $2h+1$, and asking one of them gives conditional advantage $u_h$, the probability that the other $2h$ bits tie. The useful splits therefore fall into \emph{levels}.
\begin{itemize}
  \item For $d=2m+1$, level $j$ with $0\le j\le m$ consists of the $c_j$ prefixes with $2j$ bits and $j$ ones. Each adds the advantage $4^{-j}u_{m-j}$.
  \item For $d=2m$, level $j$ with $1\le j\le m$ consists of the $c_j/2$ prefixes with $2j-1$ bits and $j-1$ ones. Each adds $2\cdot4^{-j}u_{m-j}$. The best constant has advantage $u_m$, which we count as a free level $0$.
\end{itemize}
In both cases a full level $j$ contributes $u_ju_{m-j}$, and the complete tree gives $C_m(m+1)=1$. Since $u_h/u_{h-1}=(2h-1)/(2h)$, the advantage per split at least halves from each level to the next.

\paragraph{A discrete arcsine law.}
Let $A(v)=\frac2\pi\arcsin\sqrt v$ on $[0,1]$. For $m\ge1$ and $1\le i\le m$,
\begin{equation}\label{eq:arcsine}
  A\bigl((i-1)/m\bigr)<C_m(i)<A(i/m).
\end{equation}
We use the estimates, for $h\ge1$,
\begin{equation}\label{eq:central}
  \frac1{\sqrt{\pi(h+\frac12)}}<u_h<\frac1{\sqrt{\pi h}},\quad
  u_h=\frac{1-\frac1{8h}+O(h^{-2})}{\sqrt{\pi h}} .
\end{equation}
The first pair follows since $\int_0^{\pi/2}\sin^rx\,dx$ decreases in $r$ and equals $1/(2hu_h)$, $\pi u_h/2$ and $1/((2h+1)u_h)$ at $r=2h-1,2h,2h+1$. For $v_h=\sqrt{\pi h}\,u_h$ it gives $v_h\to1$, and $\ln(v_{h+1}/v_h)=1/(8h^2)+O(h^{-3})$ is summable, which gives the expansion.

For integers $r\ge i\ge1$ we have
\begin{equation}\label{eq:recurrence}
  C_r(i)-C_{r+1}(i)=\frac{i\,u_iu_{r+1-i}}{r+1}.
\end{equation}
Both sides vanish at $i=0$, and by the ratio formula both change by $u_iu_{r-i}/(2(r+1-i))$ from $i$ to $i+1$. By \eqref{eq:central} the right side of \eqref{eq:recurrence} is less than $H_i(r+1)$, where
\[
  H_i(x)=\frac{\sqrt i}{\pi x\sqrt{x-i}}=-\frac{d}{dx}A(i/x)\qquad(x>i)
\]
is decreasing. So it is less than $\int_r^{r+1}H_i$. Summation over $r\ge m$ gives the upper bound in \eqref{eq:arcsine}, since $C_r(i)\to0$ and $A(i/r)\to0$ as $r\to\infty$. The lower bound follows from $C_m(m+1-i)=1-C_m(i)$ and $A(1-v)=1-A(v)$.

\begin{proof}[Proof of Theorem~\ref{thm:finite}, lower bounds]
Note that $A(t)=1-2\varepsilon$, since $\sqrt t=\cos(\pi\varepsilon)=\sin(\pi/2-\pi\varepsilon)$. By minimality of $p$ and \eqref{eq:arcsine}, $p>mt$ and $p-2<mt$. For $p=m+1$ the first inequality uses $t\le1$, and for $p=1$ the second uses $t>0$. Both hold for $m=0$ as well. Hence $n+1\le p\le n+2$.

Let $n\ge2$. The required advantage exceeds $C_m(p-1)$. Suppose a mixture uses in expectation at most as many splits as the levels up to $p-2$ contain, where the free level $0$ for even $d$ counts as empty. The expected number of useful splits in each level is at most its capacity, and the advantage per split decreases with the level. So the mixture has advantage at most $C_m(p-1)$, which is too small. Its number of splits therefore exceeds the capacity of level $p-2\ge n-1\ge1$, which is at least $c_{n-1}/2$. For $n\le1$ the bound is the trivial one. The next two inequalities in \eqref{eq:finite} are immediate from the definitions.
\end{proof}

\section{Depth and the upper bound}\label{sec:depth}

\begin{proof}[Proof of Proposition~\ref{prop:depth} and Theorem~\ref{thm:depth}]
By Proposition~\ref{prop:order} a best tree of depth at most $r$ may be taken ordered. Extending it to the complete ordered tree of depth $r$ and choosing the best label at each leaf does not increase the error. This proves the proposition, and it shows $D_d(f)=0$.

Let $r<d$ and $n_0=d-r$. We count wrong inputs. A target on $k\ge n_0$ free bits is read for $k-n_0$ further bits. If $n_0$ is odd, use for every $k$ the grid of sizes $P_i^k$, represented by the thresholds with fewer than $i$ zeros. If $n_0$ is even, use the grid $Q_i^k$, represented by the same thresholds on $k-1$ bits with the last bit ignored. Let $G_k$ interpolate the numbers of wrong inputs of the representatives linearly on the chosen grid. We claim that $G_k$ is symmetric and concave, and that it bounds the number of wrong inputs of every ordered nondecreasing target at its size.

For $k=n_0$ nothing more is read, and the number of wrong inputs is $\min(v,2^{n_0}-v)$. Its corner $2^{n_0-1}$ lies on the chosen grid, so the claim holds. Let $k>n_0$ and $N=k-1$. The two restrictions of a representative are representatives, and their sizes are the vertices of the path $\Gamma$ or $\Gamma'$ in Lemma~\ref{lem:path}. Since $G_N$ is affine between consecutive grid points, $G_k(v)=G_N(a(v))+G_N(b(v))$, where $(a(v),b(v))$ is the point of the path with sum $v$. By Lemma~\ref{lem:path} a feasible pair with sum $v$ satisfies $x\le a(v)\le b(v)\le y$, and concavity gives $G_N(x)+G_N(y)\le G_k(v)$. So $G_k$ is an upper bound. Its slope between consecutive grid points is the slope of a chord of $G_N$ whose endpoints are at most two grid steps apart. Neither endpoint moves to the left as $i$ grows, so the slopes do not increase and $G_k$ is concave. Symmetry follows by complementing inputs and output.

By symmetry and concavity the maximum of $G_d$ is attained at the grid point $2^{d-1}$, or at both ends of the grid interval around it. This is the size of $V_a$ with $a=d$ for odd $n_0$ and $a=d-1$ for even $n_0$, up to complementing inputs and output. In both cases $a=r+s$. So $D_r(V_a)$ is the maximum over $\mathcal R_d$, and $V_a$ is a halfspace. Given $j$ ones among the first $r$ bits, $V_a$ is positive with probability $p_j$, and averaging the smaller probabilities gives the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}, upper bound]
Put $r=\min(2p-1,d)$. If $r<d$, then $r$ is odd, and in Theorem~\ref{thm:depth} we have $a=2m$ for either parity of $d$. By Section~\ref{sec:votes} the complete tree of depth $2p-1$ for $V_{2m}$ contains exactly the levels $0,\dots,p-1$, so its advantage is $C_m(p)\ge1-2\varepsilon$. Hence $D_r(f)\le\varepsilon$ for every $f\in\mathcal C_d$. If $r=d$, this is clear.

In transformed coordinates the best answer after the first $r$ bits, with ties returned as $1$, is a nondecreasing function of these bits. By Theorem~\ref{thm:zeromax} on $r$ bits it has an exact tree with at most $\binom{r+1}{\lfloor(r+1)/2\rfloor}\le\binom{2p}p=c_p$ leaves. This proves \eqref{eq:finite}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform} and Corollaries~\ref{cor:log}--\ref{cor:fixed}]
By \eqref{eq:central}, $c_j$ lies between absolute positive multiples of $4^j/\sqrt{1+j}$ for all $j\ge0$. Since $0\le td-2n<3$, \eqref{eq:finite} gives Theorem~\ref{thm:uniform}, including the cases $n\le1$. Taking logarithms gives Corollary~\ref{cor:log}, because $R_\varepsilon(V_d)\le T_\varepsilon(V_d)\le M_\varepsilon(\mathcal C_d)$. Since $\log_2(1+td)\le\log_2(1+d)=o(d)$, Corollary~\ref{cor:exponent} follows. For fixed $\varepsilon\in(0,1/2)$ the ratio of $1+td$ to $d$ lies between $t$ and $1+t$, which gives Corollary~\ref{cor:fixed}. Parts (1) and (2) of Theorem~\ref{thm:main} are the case $\mathcal C_d=\mathcal H_d$, with $K=A/a$.
\end{proof}

\section{Comparing leaf budgets}\label{sec:compare}

Adding an ignored bit to a target changes neither $T_\varepsilon$ nor $R_\varepsilon$. In every tree fix this bit to the value with the smaller error and delete its splits. This adds no leaves and does not increase the error.

\paragraph{The two parities.}
For $d=2m$ with $m\ge1$ we show
\begin{equation}\label{eq:evenodd}
  R_\varepsilon(V_{2m+1})\le2R_\varepsilon(V_{2m}),\quad\text{with equality if }1-2\varepsilon\ge u_m.
\end{equation}
The first question for $V_{2m+1}$ leaves $H_{2m,m}$ and $H_{2m,m+1}$, which are exchanged by complementing inputs and output. This gives the inequality. For equality take an optimal ordered mixture for $V_{2m+1}$ and suppose that it is a single leaf with probability $\alpha>0$. By Section~\ref{sec:votes} the root adds the advantage $u_m$ and every other split adds at most $u_m/2$. Since the required advantage is at least $u_m$, the expected number of splits is at least one. So an expected number $\alpha$ of splits other than roots can be removed, deepest first, with a loss of at most $\alpha u_m/2$. Splitting the root in the single leaves then gains $\alpha u_m$. The size is unchanged and the advantage has grown, so mixing in a small multiple of a constant contradicts optimality. Hence the root is always split. Following one of its two subtrees at random and undoing the symmetry gives a randomized tree for $V_{2m}$ with half the expected leaves and the same error.

\begin{proof}[Proof of Proposition~\ref{prop:evensharp}]
The best constant for $V_{2m}$ has advantage $u_m=1-2\varepsilon$, so $R_\varepsilon(V_{2m})=1$. For $V_{2m-1}$ a constant has advantage $0$ and a split adds at most $u_{m-1}$. So at least $u_m/u_{m-1}=1-1/(2m)$ expected splits are needed. Mixing the tree with one question and a constant attains this value, so $R_\varepsilon(V_{2m-1})=2-1/d$. Since $V_{d-1}\in\mathcal H_d\subseteq\mathcal R_d$, the last claim follows.
\end{proof}

\paragraph{A depth cap.}
Let $D=2m+1$, which is $d$ or $d+1$. By \eqref{eq:evenodd}, $R_\varepsilon(V_D)\le B_*$. We claim that some optimal ordered mixture for $V_D$ has depth at most $2j_*+7$. This is clear if $j_*>m$. Otherwise write $j=j_*$ and $\gamma=4^{-j}u_{m-j}$, the advantage of a split at level $j$. The expected number of splits is less than $B_*\le c_j/2$, so on average at least $c_j/2$ of the splits of level $j$ are missing. Enlarge every tree by the splits of the exact tree for $V_{2j+1}$ on the first $2j+1$ bits, which contains all of level $j$ and has $c_{j+1}-1<4c_j$ splits. This adds an expected number $\alpha>0$ of splits, with $\alpha<4c_j$, and an advantage of at least $c_j\gamma/2\ge\alpha\gamma/8$.

Conversely, let $\beta$ be the expected number of splits at depth at least $2j+7$. Truncating at this depth loses an advantage of at most $\beta\gamma/16$, since the removed useful splits have level at least $j+4$. If $\beta>0$, mix the enlarged and the truncated trees with weights proportional to $\beta$ and $\alpha$. The expected size is unchanged and the advantage has grown, which contradicts optimality as before. So $\beta=0$.

\begin{proof}[Proof of Theorem~\ref{thm:compare} and Lemma~\ref{lem:additive}]
The lower bounds hold because $V_d\in\mathcal C_d$. For $f\in\mathcal C_d$ and even $d$, view $f$ as a target in $\mathcal R_{d+1}$ that ignores the last bit. By Corollary~\ref{cor:oddtransfer} in dimension $D$, an optimal mixture for $V_D$ of depth at most $2j_*+7$ gives a randomized ordered tree for $f$ with error at most $\varepsilon$, at most $B_*$ expected leaves and the same depth cap. For even $d$ draw the ignored bit in advance and skip its questions. Hence $W_\varepsilon(\mathcal C_d)\le B_*$, and \eqref{eq:round} with $h=\min(d,2j_*+7)$ gives the bound for $M_\varepsilon(\mathcal C_d)$. For odd $d$ use $\lceil B_*\rceil=\lceil R_\varepsilon(V_d)\rceil\le T_\varepsilon(V_d)$.

Since $B_*\ge1$, we have $j_*\ge1$ and $2B_*\le c_{j_*}<8B_*$ by minimality and $c_j\le4c_{j-1}$. By \eqref{eq:central}, $2j_*=\log_2B_*+\frac12\log_2(1+j_*)+O(1)$. This first shows that $1+j_*$ and $1+\log_2B_*$ are comparable, and then it gives Lemma~\ref{lem:additive}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ratio} and Theorem~\ref{thm:main}(3)]
By Theorem~\ref{thm:uniform}, $T_\varepsilon(V_d)\to\infty$ exactly when $td\to\infty$. By Theorem~\ref{thm:compare} and Lemma~\ref{lem:additive}, for odd $d$ the difference $M_\varepsilon(\mathcal C_d)-T_\varepsilon(V_d)$ is nonnegative and at most an absolute multiple of $1+\log_2T_\varepsilon(V_d)$. This gives the ratio. For $\varepsilon\le e$ we have $td\ge\cos^2(\pi e)\,d$, which gives uniformity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:votedepth}]
Let $d=2m+1$ and $L=T_\varepsilon(V_d)$. Choose an ordered tree of least error among those with at most $L$ leaves. It is optimal, so it has $L$ leaves. If $i>m$, its depth is at most $d\le2i-1$. Let $i\le m$. Since $L-1<c_i$, some prefix of level $i$ is not a split. Adding it and its missing ancestors takes at most $2i+1$ splits and gains at least $\gamma_i=4^{-i}u_{m-i}$. Put $k=i+\lceil\log_2(2i+1)\rceil+1$. A split at depth at least $2k$ has advantage at most $2^{-(k-i)}\gamma_i\le\gamma_i/(2(2i+1))$. If the depth exceeded $2k+2i$, a longest path would contain at least $2i+1$ splits at depth at least $2k$. Removing the $2i+1$ deepest splits of the tree one at a time would lose at most $\gamma_i/2$ and leave all depths up to $2i$ intact. Adding the missing prefix with its ancestors would then reduce the error within the same budget, a contradiction. So the depth is at most $2k+2i$.
\end{proof}

\section{The leading factor}\label{sec:leading}

We work in dimension $2m+1$ and let $n$ be any integer with $1\le n<m$, where $n\to\infty$ and $m-n\to\infty$. Measure the number of splits in units of $c_n$, and measure advantage from $C_m(n)$ in units of $w=u_nu_{m-n}$. Give each split of level $n+l$ the \emph{reward} $4^{-l}u_{m-n-l}/u_{m-n}$ and every other split the reward $0$. Since $c_n=4^nu_n$, the advantage of a split is $w/c_n$ times its reward. So in these units cost and advantage are both sums over the splits divided by $c_n$, up to the origin of the advantage. For real $z$ let $F_{m,n}(z)$ be the least expected number of splits divided by $c_n$ among randomized ordered trees with advantage at least $C_m(n)+zw$, or $+\infty$ if there is none. By mixing, $F_{m,n}$ is convex and nondecreasing. For fixed $l$, the full level $n+l$ contributes $w(1+o(1))$ by \eqref{eq:central}. So every bounded set of $z$ is eventually feasible. Let $h$ be a fixed integer, which may be negative. For large $n$ and $m-n$ the exact tree for the vote of the first $2(n+h)-1$ bits, relabeled for the full vote, contains all levels below $n+h$. We call it the \emph{prefix tree} of $2(n+h)-1$ bits. It has fewer than $c_{n+h}$ splits, and $c_{n+h}/c_n$ tends to $4^h$ and is at most $4^h$ for $h\ge0$. If a set of $z$ is bounded above by an integer $H\ge0$, then the prefix tree with $h=H+1$ eventually has enough advantage, so $F_{m,n}\le4^{H+1}$ on this set.

\paragraph{The window.}
Fix $K$ and keep only the splits at depths from $2(n-K)$ to $2(n+K)$. Treat the prefixes with $2(n-K)$ bits and margin $2i$, $|i|\le2K$, as free roots of separate trees. Other prefixes cannot reach margin zero inside the window. There are $\binom{2(n-K)}{n-K+i}$ roots of margin $2i$. This number divided by $c_n$ is the weight of their mean cost and of their mean reward, and it tends to $4^{-K}$. The reward of a split of level $n+l$ tends to $4^{-l}$. Averaging over the roots of equal margin loses nothing. The limiting problem with total reward at least $K+z$ is exactly $Q_K(z)$. The full forest earns $2K+1$. For $-K<z<K+1$ the finite problems converge to $Q_K(z)$, also when their requirement is $K+z+o(1)$. Indeed the choices form a fixed compact set, and mixing in a little of the full forest makes every requirement below $2K+1$ strictly feasible.

Fix $H\ge1$ and let $|z|\le H$ and $K>H+4$. For an upper bound on $F_{m,n}$, take the prefix tree of $2(n-K)-1$ bits, which contains all levels below $n-K$, add all ancestors of the free roots, and use an optimal forest in the window. The first tree has fewer than $c_{n-K}$ splits, and $c_{n-K}/c_n\to4^{-K}$. At distance $q\ge1$ above the roots, the ancestors have margins at most $4K+q$ in absolute value. So there are at most $(8K+2q+1)\binom{2(n-K)-q}{\lfloor(2(n-K)-q)/2\rfloor}$ of them, and the central binomials shrink geometrically in $q$. In our units the total additional cost has an upper limit of $O((K+1)4^{-K})$, and
\begin{equation}\label{eq:Fupper}
  \limsup F_{m,n}(z)\le Q_K(z)+O\bigl((K+1)4^{-K}\bigr).
\end{equation}
For a lower bound, levels before the window contribute at most $C_m(n-K)$. After the window each split has reward at most $2^{-K}$, since the advantage per split at least halves with each level. The optimal cost is eventually at most $4^{H+2}$, so
\begin{equation}\label{eq:Flower}
  \liminf F_{m,n}(z)\ge Q_K\bigl(z-4^{H+2}2^{-K}\bigr).
\end{equation}

The functions $Q_K$ are nonnegative, nondecreasing and convex. The part of the prefix tree with $h=H+3$ inside the window shows $Q_K\le4^{H+3}$ on $[-H-1,H+1]$ for large $K$, so their slopes on $[-H-\frac12,H+\frac12]$ are at most $2\cdot4^{H+3}$. By \eqref{eq:Fupper} and \eqref{eq:Flower}, for $|z|\le H$ and large $K$ the upper and the lower limit of $F_{m,n}(z)$ differ from $Q_K(z)$ by at most $A_H2^{-K}$, with $A_H$ independent of $z$. Letting $K\to\infty$, we see that $F_{m,n}(z)$ converges to a limit $F(z)$ with $|Q_K(z)-F(z)|\le A_H2^{-K}$. The limit is convex and finite, hence continuous. As the $F_{m,n}$ are nondecreasing, convergence on a fine finite grid makes the convergence uniform for $|z|\le H$. This proves (5) and the first part of (1) in Theorem~\ref{thm:leading}.

$F$ is positive. For given $z$ choose an integer $h>1+|z|$. The levels before $n-h$ leave at least one unit of required reward for large $n$ and $m-n$, and each split of a later level has reward at most $4^h$. Finally replace $n$ by $n+1$. Since $C_m(n+1)=C_m(n)+w$, $c_{n+1}/c_n\to4$ and $u_{n+1}u_{m-n-1}/w\to1$, the same optimization with shifted origin gives $F(z+1)=4F(z)$.

\paragraph{An affine piece.}
Charge the price $1/2$ for each split, and maximize the expected sum of the rewards minus the prices without a constraint. The reward at level $n+l$ is $1$ for $l=0$ and at most $1/2$ for $l\ge1$. So splits deeper than $2n$ can be omitted. A split at depth $2n-1$ has reward $0$ and at most one child with reward $1$, so together with its children its net value is at most zero. Hence some optimal tree stops by depth $2n-1$. Its splits at level $n-1$ each have reward $r_n=4u_{m-n+1}/u_{m-n}\to4$. Adding the prefix tree of $2n-1$ bits takes at most $c_n$ splits, with total price at most $c_n/2$, and each missing split of level $n-1$ would add the reward $r_n$. By optimality at most $c_n/(2r_n)$ of them are missing. The number $\mathcal N$ present thus satisfies
\[
  \frac{\mathcal N}{c_n}\ge\frac{c_{n-1}}{c_n}-\frac1{2r_n}\longrightarrow\frac18 .
\]
Each such split has two children, of margins $1$ and $-1$. Split each child, and then split its unique child of margin zero at depth $2n$. Each of these $2\mathcal N$ additions uses two splits, with total price $1$, and adds the reward $1$, so the priced value does not change. After division by $c_n$ we obtain two optimal trees whose normalized advantages differ by $2\mathcal N/c_n$, with lower limit at least $1/4$. Mixtures of the two trees show that $F_{m,n}$ is affine with slope $2$ between these advantages, since a smaller cost at any of them would improve the priced value.

The smaller of the two advantages is at most $0$, since the tree stops before level $n$. It is at least $-1/2$, since the prefix tree has normalized advantage $0$ and normalized price at most $1/2$. As $\mathcal N\le c_{n-1}$, the endpoints stay bounded. Along a convergent subsequence, uniform convergence gives an interval of length at least $1/4$ on which $F$ is affine with slope $2$. If $4^{-z}F(z)$ were constant, $F$ would be a positive exponential, which is affine on no interval. This proves (2) and (3).

\section{The phase and the two votes}\label{sec:phase}

Let $\varepsilon_0\le\varepsilon\le\varepsilon_1$ and $n=\lfloor mt\rfloor$. Then $n$ and $m-n$ are at least positive multiples of $m$ for large $m$, and all error terms below are uniform. Summing \eqref{eq:recurrence} and using \eqref{eq:central},
\[
  C_m(n)=\sum_{r>m}H_n(r)\Bigl[1-\frac18\Bigl(\frac1n+\frac1{r-n}\Bigr)+O(m^{-2})\Bigr].
\]
Since $|H_n''|\le O(m^{-2})H_n$ on $[m,\infty)$, the trapezoidal rule gives $\sum_{r>m}H_n(r)=A(n/m)-\frac12H_n(m)+O(m^{-2})$. In the correction term we may replace the sum by an integral. With $H_n(x)\bigl(\frac1n+\frac1{x-n}\bigr)=\frac1{\pi\sqrt n\,(x-n)^{3/2}}$ this yields
\[
  C_m(n)=A\Bigl(\frac nm\Bigr)-\frac{\frac14+\frac n{2m}}{\pi\sqrt{n(m-n)}}+O(m^{-2}).
\]
As $A'(v)=1/(\pi\sqrt{v(1-v)})$ and $u_nu_{m-n}=(1+O(m^{-1}))/(\pi\sqrt{n(m-n)})$, Taylor's formula gives
\begin{equation}\label{eq:phase}
  \frac{A(t)-C_m(n)}{u_nu_{m-n}}=\{mt\}+\frac14+\frac t2+O(m^{-1}).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:leading}(4)]
The required advantage is $1-2\varepsilon=A(t)$. For odd $d$, \eqref{eq:phase} and the uniform convergence $F_{m,n}\to F$ give \eqref{eq:leading} for $R_\varepsilon(V_d)$, since one extra leaf is negligible. For even $d$ use equality in \eqref{eq:evenodd}, which applies for large $m$ because $u_m\to0$. By Proposition~\ref{prop:rounding}, $T_\varepsilon(V_d)$ exceeds $R_\varepsilon(V_d)$ by at most $d=o(c_n)$. For odd $d$, Theorem~\ref{thm:compare} gives the same for $W_\varepsilon(\mathcal C_d)$ and $M_\varepsilon(\mathcal C_d)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Put $z_m=\{(m-1)t\}+\frac14+\frac t2$. By Theorem~\ref{thm:leading},
\[
  \rho_m=\frac{2F(z_m)}{F(z_m+t)}+o(1).
\]
Indeed, if $\lfloor mt\rfloor=\lfloor(m-1)t\rfloor$, the phase for $V_{2m}$ is $z_m+t$. Otherwise it is $z_m+t-1$, and the quotient of the central binomials tends to $1/4$, which $F(z-1)=F(z)/4$ compensates. By convexity
\[
  F(z_m+t)\le(1-t)F(z_m)+tF(z_m+1)=(1+3t)F(z_m),
\]
which proves (1), and (3) follows since $2/(1+3t)>1$ for $t<1/3$.

Let $\sigma_m=\Lambda(V_{2m+1})/\Lambda(V_{2m})$. By Theorem~\ref{thm:leading} the two votes have the same $m$, $n$ and phase, so $\sigma_m\to2$. Moreover
\[
  \prod_{m=1}^h\rho_m=\frac{\Lambda(V_1)}{\Lambda(V_{2h+1})}\prod_{m=1}^h\sigma_m .
\]
By Corollary~\ref{cor:log}, $\Lambda(V_{2h+1})^{1/h}\to2^{2t}$, and the $h$th root of the last product tends to $2$. This proves (2). If $\varepsilon>1/4$, then $t<1/2$ and the limit in (2) exceeds $1$, so $\rho_m>1$ infinitely often, which is (4).
\end{proof}

\section{Finite checks and a limit of the method}\label{sec:checks}

The script \texttt{compute.py} enumerates all $\val{targets_total}$ targets on $d$ bits with $1\le d\le6$ that are ordered in the natural order and nondecreasing. It compares their sizes at the $2^{d-1}$ errors $\varepsilon=x/2^d$ with integers $0\le x<2^{d-1}$. This covers all $0\le\varepsilon<1/2$, since the error of a tree is a multiple of $2^{-d}$. For $d\in\{1,3,5\}$ the vote has the largest $T_\varepsilon$ at each of these errors. For $d\in\{2,4,6\}$ the larger of $T_\varepsilon(V_d)$ and $T_\varepsilon(V_{d-1})$ is the maximum at each of them, and $T_\varepsilon(V_d)$ alone is below the maximum at exactly half of them. The script also checks \eqref{eq:recurrence} in rational arithmetic and \eqref{eq:arcsine} numerically for $m\le120$, and it computes Table~\ref{tab:vote} by dynamic programming. In the same way it computes the values $4^{-z}Q_{12}(z)$ that estimate $\omega$ and compares them with those for $K=9$. No proof relies on these checks.

The comparison for even $d$ in the open questions of Section~\ref{sec:main} has no analogue for whole profiles. Take the halfspace with weights $(3,3,2,2)$ and threshold $6$, and charge $(3,1,0,1)$ for a split at depth $0,1,2,3$, plus one for each wrong input. The least total is $6$ for this halfspace but only $5$ for both $V_4$ and $V_3$. So each of the two votes has a tree whose profile no randomized tree for this halfspace matches in the sense of Theorem~\ref{thm:profile}. This does not decide the comparison of leaf numbers alone, which is open.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Uniform\penalty1000{}Decision\penalty1000{}Tree\penalty1000{}Size\penalty1000{}Law\penalty1000{}Hardest} ($797$ declarations axiom-checked in the sealed snapshot, plus $72$ generated lemmas; $795$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $27$ of $30$ ($90\%$) proved in pure-kernel Lean~4; $3$ written, left out of the Lean counts (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 27/27 exact (automated check only). Witnesses (UniformDecisionTreeSizeLawHardest/axioms.out): 19 of 19 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($60$ definitions, $27$ theorem signatures), $19$ of $19$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/how-many-leaves-does-the-hardest-halfspace-need}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:halfspace}: Halfspaces are ordered & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}halfspace\_\allowbreak{}admissible} \\
Lemma~\ref{lem:counts}: Node counts & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}node\_\allowbreak{}counts} \\
Lemma~\ref{lem:attained}: Attained optima & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}optima\_\allowbreak{}attained} \\
Lemma~\ref{lem:repeat}: Repeated questions & Lean Kernel & \texttt{Vote\penalty1000{}Trees.\allowbreak{}tree\penalty1000{}Size\_\allowbreak{}eq\_\allowbreak{}unrestricted} \\
Theorem~\ref{thm:main}: The hardest halfspace & Lean Kernel & \texttt{Vote\penalty1000{}Trees.\allowbreak{}hardest\_\allowbreak{}halfspace\_\allowbreak{}size\_\allowbreak{}law} \\
Theorem~\ref{thm:finite}: Finite bounds & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}finite\_\allowbreak{}size\_\allowbreak{}bounds} \\
Theorem~\ref{thm:uniform}: Uniform size law & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}uniform\_\allowbreak{}size\_\allowbreak{}law} \\
Corollary~\ref{cor:log}: Logarithm of the size & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}log\_\allowbreak{}size\_\allowbreak{}law} \\
Corollary~\ref{cor:exponent}: Uniform exponent & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}uniform\_\allowbreak{}exponent} \\
Corollary~\ref{cor:fixed}: Fixed error & Lean Kernel & \texttt{Vote\penalty1000{}Trees.\allowbreak{}vote\_\allowbreak{}size\_\allowbreak{}fixed\_\allowbreak{}error} \\
Proposition~\ref{prop:stopping}: Stopping formula & Lean Kernel & \texttt{Vote\penalty1000{}Trees.\allowbreak{}vote\_\allowbreak{}stopping\_\allowbreak{}formula} \\
Theorem~\ref{thm:zero}: Exact trees & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}zero\_\allowbreak{}error\_\allowbreak{}bound} \\
Theorem~\ref{thm:zeromax}: Largest exact trees & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}zero\_\allowbreak{}error\_\allowbreak{}maximum} \\
Theorem~\ref{thm:profile}: Profile criterion & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}profile\_\allowbreak{}criterion} \\
Corollary~\ref{cor:oddtransfer}: Transfer from the odd vote & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}odd\_\allowbreak{}vote\_\allowbreak{}transfer} \\
Proposition~\ref{prop:order}: Order costs nothing & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}exists\_\allowbreak{}ordered\_\allowbreak{}tree} \\
Theorem~\ref{thm:compare}: Comparison with the vote & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}comparison\_\allowbreak{}to\_\allowbreak{}vote} \\
Lemma~\ref{lem:additive}: Size of the additive term & Lean Kernel & \texttt{Vote\penalty1000{}Trees.\allowbreak{}additive\_\allowbreak{}term\_\allowbreak{}expansion} \\
Corollary~\ref{cor:ratio}: Ratio in odd dimensions & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}odd\_\allowbreak{}ratio\_\allowbreak{}limit} \\
Proposition~\ref{prop:votedepth}: Depth of an optimal vote tree & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}odd\_\allowbreak{}vote\_\allowbreak{}depth} \\
Proposition~\ref{prop:rounding}: Rounding & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}rounding\_\allowbreak{}bound} \\
Proposition~\ref{prop:roundsharp}: Rounding is sharp & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}rounding\_\allowbreak{}bound\_\allowbreak{}sharp} \\
Proposition~\ref{prop:evensharp}: The even factor two is optimal & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}even\_\allowbreak{}factor\_\allowbreak{}sharp} \\
Theorem~\ref{thm:leading}: Leading factor & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}leading\_\allowbreak{}factor} \\
Theorem~\ref{thm:pair}: Two votes on $2m$ bits & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}vote\_\allowbreak{}pair\_\allowbreak{}comparison} \\
Proposition~\ref{prop:depth}: Best tree of a given depth & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}depth\_\allowbreak{}law} \\
Theorem~\ref{thm:depth}: Worst error at a given depth & Lean Kernel & \texttt{Vote\penalty5000{}Trees.\allowbreak{}worst\_\allowbreak{}depth\_\allowbreak{}error} \\
Lemma~\ref{lem:path}: Feasible pairs & Written & Written proof. The Lean library has no such paths. It collects the conditions on the two sizes in the definition Feasible and proves them in feasible\_of, outside the compared statements. \\
Lemma~\ref{lem:product}: Two shadows & Written & Written proof. The Lean library proves the inequality for an initial and a final segment as shadow\_mul\_shadow, by recursion on the first element, outside the compared statements. \\*
Lemma~\ref{lem:lines}: Supporting lines & Written & Written proof. The Lean library proves the inequality for the two restrictions of an ordered nondecreasing target as exists\_line, outside the compared statements. \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\needspace{5\baselineskip}
\section{Reproducibility and use of AI}\label{sec:replay}

All $44$ checks in \texttt{compute.py} pass. The script uses the Python standard library and a helper module that records checks and values, and \texttt{plot.py} draws the graphical abstract of the illustrated edition with its functions. This paper's public repository holds the Lean~4 library, \texttt{axioms.out}, \texttt{fidelity.json} and \texttt{receipt.json}, and its folder \texttt{paper/} contains the two scripts, the helper module and the recorded values \texttt{numbers.json}. Four entries of \texttt{fidelity.json} are marked as main. They belong to three theorems of the library, which are our main results, Theorems~\ref{thm:main} and~\ref{thm:uniform} and Corollary~\ref{cor:log}. The $27$ statements compared in Lean are Lemmas~\ref{lem:halfspace}--\ref{lem:repeat} and all theorems, corollaries, propositions and Lemma~\ref{lem:additive} of Section~\ref{sec:main}. The library contains no \texttt{sorry} and no \texttt{native\_\allowbreak{}decide}, assumes no external theorem, and uses only the three standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.sound}. Its file \texttt{Size\penalty5000{}Law.lean} proves Theorem~\ref{thm:uniform} with $a=1/128$ and $A=24$.

The Lean proofs do not follow this paper in every step. They prove the case of Harper's theorem that is needed by an induction of their own, and they obtain $F$ from the dual problems with a price for the error. The file \texttt{lean-\allowbreak{}proof.md} compares the two routes. Lemmas~\ref{lem:path}--\ref{lem:lines}, \eqref{eq:wave}, Table~\ref{tab:vote} and the finite checks are not among the compared statements. AI systems developed the proof, the Lean formalization and the manuscript. No human mathematician has yet refereed the proof.

\end{document}